%% file: main.tex
\documentclass[11pt]{article}
\input{preamble}

\title{Proving language models right or wrong about neural networks}
\author{Tejasvi Singh Tomar\\[2pt] \normalsize ORCID \href{https://orcid.org/0000-0003-4668-3639}{0000-0003-4668-3639}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
When a language model explains what a neural network computes, tests on sample inputs cannot show that the explanation is
right.
We turn each explanation into a claim that can be proven or refuted: the model writes a short program, and the kernel of the
proof assistant Lean checks a proof that the program agrees with the network, or that it does not.
With counterexamples as feedback, Claude Opus~5.6 wrote programs proven equal to 24 of 27 one-layer attention-only transformers
on all of their inputs.
For 40 of 70 trained networks without a planted rule, it wrote programs at least ten times shorter than the network and proven
to agree with it on 99\% of the input space; the proofs succeed for every network with two inputs but rarely for networks with
five or more.
We then asked thirteen models, ten of them added after the first results, for 2{,}600 explanations, one reply each and without a
check.
Of the valid programs given with a confidence of at least 80\%, none is proven wrong for the four Claude models and for three
of the four Gemini models that mostly return no program, but 49\% to 85\% are for Gemini~3.1 Pro, Gemini~3.8 Flash, Gemma 4 26B and
gpt-oss-120b.
A proof can miss the point: one program agrees with its network on 99\% of the input space but on only 35\% of the real data,
which lie in a corner of it.
\end{abstract}

\input{sec1_intro}
\input{sec2_related}
\input{sec3_method}
\input{sec4_results}
\input{sec4b_results}
\input{sec5_discussion}
\input{sec5_limits}
\input{sec6_trust}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full
responsibility for its content.

\bibliographystyle{plainnat}
\bibliography{refs}

\input{appendix}

\end{document}

%% file: preamble.tex
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper, margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath, amssymb}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{array}
\usepackage{multirow}
\usepackage[font=small, labelfont=bf, margin=0pt]{caption}
\usepackage{enumitem}
\usepackage{listings}
\usepackage{tikz}
\usetikzlibrary{positioning, arrows.meta, calc, patterns, patterns.meta}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage[numbers, sort&compress]{natbib}

\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Tejasvi Singh Tomar}, pdftitle={Proving language models right or wrong about neural networks}}

\definecolor{cblue}{HTML}{257DE0}      %
\definecolor{corange}{HTML}{F47230}    %
\definecolor{caqua}{HTML}{00B894}      %
\definecolor{gridc}{HTML}{E7E7E7}      %
\definecolor{axisgray}{HTML}{C2C2C2}   %
\definecolor{inkp}{HTML}{191919}       %
\definecolor{inks}{HTML}{666666}       %
\definecolor{plane}{HTML}{F9F9F9}      %
\definecolor{pendred}{HTML}{C8102E}    %

\pgfplotsset{
  pr axis/.style={
    axis line style={axisgray, line width=0.4pt},
    tick style={axisgray, line width=0.4pt},
    major tick length=2.5pt,
    tick align=outside,
    axis x line*=bottom, axis y line*=left,
    grid=major, grid style={gridc, line width=0.4pt},
    tick label style={font=\sffamily\footnotesize, text=inks},
    label style={font=\sffamily\footnotesize, text=inks},
    every axis title/.append style={font=\sffamily\small, text=inkp},
  },
}

\lstdefinestyle{prog}{language=Python, basicstyle=\ttfamily\scriptsize, keywordstyle=\color{inkp}\bfseries,
  commentstyle=\color{inks}, columns=fullflexible, keepspaces=true, showstringspaces=false, breaklines=true,
  breakatwhitespace=true, postbreak=\mbox{\textcolor{inks}{$\hookrightarrow$}\space}, aboveskip=0pt, belowskip=0pt,
  xleftmargin=0pt, frame=none}
\newsavebox{\figoneprog}

\newcommand{\file}[1]{\texttt{\detokenize{#1}}}

%% file: sec1_intro.tex
\section{Introduction}\label{sec:intro}

Language models are now asked to explain neural networks: given the weights, say what the network computes.
Benchmarks and studies measure how well language models do this \citep{weightbench, sparks, auditors}, and an answer usually
counts as right when a few thousand test inputs find no counterexample.
A test on finitely many inputs cannot show that an explanation is right, so a confident explanation can be wrong without anyone
noticing.

We make the explanation a theorem.
The language model writes a short program, an automatic prover searches for a certificate, and the kernel of the proof
assistant Lean checks it \citep{lean4, mathlib}; the kernel is the small core that re-checks every step of a proof, and only it
has to be trusted.
For the feedforward networks, the theorem states either that program and network agree on a given target for every evaluation of
the network in 32-bit floating point (float32), in any order of summation, or that the two provably disagree on a given part of the
input space.
For classifiers the target is the same answer on 99\% of the volume of the input box $[-1,1]^d$.
The theorems for transformers use exact real arithmetic on the float32 weights instead.
For 93 of the 148 proofs of agreement on a share of the volume, we also list the regions outside which program and network agree
exactly; 53 of these maps are Lean theorems, and 40 are computed from the certificate.
Figure~\ref{fig:idea} shows the pipeline on one network.

\begin{figure}[tb]
  \centering
  \includegraphics{fig1}
  \caption{The pipeline on a policy trained with reinforcement learning on the acrobot task.
    In the loop condition, Claude Opus~5.6 read the network's 1{,}315 parameters and wrote the program shown verbatim; its numeric
    constants contain 12 digits, our measure of length (Section~\ref{sec:length}).
    Classes~0 and~2 are torques of $-1$ and $+1$; the program never chooses class~1 (no torque).
    An untrusted search builds a certificate, Lean's kernel checks it, and the result is a theorem in one of two forms.
    Failed attempts return to the model with counterexamples.}
  \label{fig:idea}
\end{figure}

This makes two questions measurable: how far provable explanations reach on networks without a planted rule, and how often a
confident explanation given without a check is wrong, decided by proof rather than by sampling.

\paragraph{Contributions.}
\begin{enumerate}[leftmargin=*, itemsep=1pt, topsep=2pt]
  \item In the loop condition, Claude Opus~5.6 wrote programs proven equal to 24 of 27 one-layer attention-only transformers on all
    of their $10^9$ to $10^{10}$ inputs, in exact arithmetic; even with their true programs, the prover cannot handle the other
    three (Section~\ref{sec:res-tf}).
  \item For networks of low input dimension, proofs of agreement succeed, and beyond that they rarely do: programs are proven for
    40 of the 70 networks without a planted rule, among them all 25 of input dimension 2 and 1 of the 25 of dimension 5 to 8.
    A weaker regret theorem$^{\dagger}$ covers 7 more networks of dimension 5 to 8 (Sections~\ref{sec:res-100}
    and~\ref{sec:res-regret}).
  \item We asked thirteen models from four makers, ten of them added after the first results$^{\dagger}$, for 2{,}600
    explanations, one reply each and without a check.
    On the planned measure, the share of confident usable explanations proven wrong, models differ widely: none is proven wrong
    for each of the four Claude models (0 of 12 to 0 of 98) and for Gemini~4 Carbon, Gemini~4 Neon and Gemini Helium (0 of 16 to
    0 of 28), which like Gemini~4 Argon (3.0\%) mostly return no usable program; the share is 10.4\% for DeepSeek V4.1 Flash and
    49\% to 85\% for Gemini~3.1 Pro, Gemini~3.8 Flash, Gemma 4 26B and gpt-oss-120b.
    Each Claude model states less than 50\% confidence for 92\% to 99\% of its wrong explanations$^{\dagger}$; for Claude Haiku~5.5,
    12 of 20 sampled low-confidence replies are placeholders rather than attempts (Section~\ref{sec:res-wrong}).
  \item Agreement on 99\% of the volume can coexist with frequent disagreement where inputs occur: for 38 controllers, the regions
    where program and network may differ fill about 1\% of the box but hold up to 57\% of the visited states, and one program proven
    on 99\% of its box disagrees with its network on 65\% of the data rows (Sections~\ref{sec:res-maps} and~\ref{sec:res-rows}).
  \item For five of the public ACAS~Xu networks, we prove that at least $1.33 \times 10^{-8}$ to $1.18 \times 10^{-3}$ of the
    box breaks the left-right symmetry, far below the sampled 0.04\% to 7.4\%; programs written without being told which
    system they explain keep the symmetry at 59\% to 80\% of their turn advisories, 2 to 10 percentage points more often than their networks
    (Section~\ref{sec:res-public}).
\end{enumerate}

%% file: sec2_related.tex
\section{Related work}\label{sec:related}

\paragraph{Programs from weights.}
Language models already turn small trained networks into programs in a counterexample loop \citep{nndc}, agents decompile
networks in a benchmark \citep{decompilebench}, and other studies recover symbolic features, policies or decompiled
transformers from weights \citep{wetzel, crayton, hudecomp}; in all of these works the program is tested rather than proven.
GlassBox proves with the SMT solver Z3 that a program written by a tool stays within a given error of a trained network on a
whole box, for one of its four networks, which was trained on a known law \citep{glassbox}.
The tiny-bayes project fits a formula and proves the formula in Lean \citep{tinybayes}.
Numeroso decodes exact dynamic programs from trained min-aggregation graph networks with an algorithm rather than a language model; the
theorems about this class of networks are proven in Lean, but the quantities that certify each trained network are measured in
double precision without a proof \citep{numeroso}.
We prove statements about each specific trained ReLU network in the kernel, including its float32 execution, and our programs
come from language models.

\paragraph{Transformers.}
Compact proofs give structural accuracy bounds for trained Max-of-$k$ transformers, up to Max-of-20, without machine checking
and without equality to a program \citep{compactproofs, crosscoder}.
D'Souza proves in Lean the regions of correctness and the failures of one trained one-layer transformer with rounded weights
\citep{dsouza}.
Hadad et al.\ prove with verifiers that extracted circuits agree with a model on continuous regions \citep{hadad}, and
Transformer Programs yield exact programs only from architectures constrained to be programs \citep{trprograms}.

\paragraph{Error rates of explanations.}
Frontier models answer questions about weights confidently, but their answers do not track changed behaviour on finite cases
\citep{sparks}.
Single prompts to GPT models recovered planted relationships in small networks but became unreliable in larger ones
\citep{auditors}, and plug-in estimates yield false near-threshold claims about circuits in 38\% of the cases studied \citep{priceknowing}.
WeightBench evaluates language models as weight-space programmers \citep{weightbench}, and proofs or certificates decide success
where language models write networks rather than read them \citep{spec2weights, garrido}.

\paragraph{Volume bounds, region maps and Lean formalizations.}
Sound bounds on the volume where a property fails exist for the ACAS~Xu property $\phi_2$, without float32 rounding \citep{boetius}.
Maps of ReLU networks come from exact linear regions \citep{mangrove}, from approximations of preimages \citep{premap, premap2},
and from exact restrictions to lines and planes \citep{exactline, syrenn}.
ExactLine and SyReNN also observed on exact slices that ACAS~Xu violates its left-right symmetry.
AIMOS and CAISAR measured the asymmetry by sampling \citep{aimos, caisar}.
TorchLean formalizes networks in Lean with bound propagation, but its documentation says that its soundness theorem ``doesn't
discharge the rounded-execution assumptions of a native run'' \citep{torchlean}; for the feedforward networks, our theorems
cover every float32 evaluation in any order of summation.

\paragraph{What we do not claim.}
We claim none of the following: the first translation of networks by language models, the first counterexample loop,
the first proof that a readable program agrees with a network, the discovery of the ACAS~Xu asymmetry, or the first
measurement of misreadings.

%% file: sec3_method.tex
\section{Method}\label{sec:method}

\subsection{Networks and targets}\label{sec:nets}
The suite holds 100 fully connected ReLU networks with float32 weights, fixed before any language model saw one of them.
Their input dimension $d$ ranges from 2 to 8, and their inputs are scaled to the input box $[-1,1]^d$.
Thirty networks were trained on public tables from OpenML \citep{openml}, 29 imitate dynamic-programming policies or
predict simulated outcomes, and 11 are policies trained by reinforcement learning with PPO \citep{ppo}.
We call these 70 the networks without a planted rule.
The other 30 networks were trained on a short formula or Boolean function and form a control group with a planted rule.
Sizes cycle through one hidden layer of 16 units, two of 32, two of 100 (10{,}000 weights or more) and three of 24.
Thirteen planned reinforcement-learning networks were replaced by a rule fixed in advance: 9 became simulations and 4 were
rebuilt (Appendix~\ref{app:deviations}).

A program agrees with a classifier when it gives the network's answer on at least 99\% of the volume of the input box.
For a network with one clipped output, the target is instead a bound at every point: the program stays within 0.1 of the
output everywhere, which is 5\% of the output range.
On finite domains, the program must give the network's answer on every input.
The network's answer means the answer of every float32 evaluation, in any order of summation (floating-point addition is not
associative), in any rounding mode and at any rounding of the input.

\paragraph{Programs.}\label{sec:length}
A program is a Python function of at most 50 lines with at most 80 numeric constants, no imports and no strings.
Its length is the number of digits in its numeric constants.
The length of a network is the number of digits of its weights, each written in the shortest decimal form that reads back as the
same float32.
The plan counts a network as explained when a program at least three times shorter than the network is proven to agree with
it; for every proven network without a planted rule, the shortest proven program turned out to be at least ten times shorter.
An explanation given in one reply counts as right when its program meets the target, whatever its length.
For transformers, a program is a finite automaton that reads the sequence once from left to right, given by a start state, a
step function and an output function, with at most 200{,}000 reachable states.

\subsection{Proving a program right}\label{sec:prove-right}
The program is turned into a decision tree over exact rational expressions.
An untrusted search then cuts the input box into smaller boxes and bounds the network on each of them with affine arithmetic,
relaxing every ReLU soundly and adding an allowance for float32 rounding in every layer.
The resulting tree of boxes is the certificate, and Lean re-evaluates every box of the certificate in exact integers inside the
kernel.
A box either proves the claim, leaves undecided a thin strip along a decision boundary of the program, or is left undecided as a
whole; the theorem bounds the volume on which program and network may disagree.
A second kernel run (leanchecker) replays every module.
A separate script compares the weights and programs in Lean with the originals: this translation from Python to Lean lies
outside the kernel.
We also built a second engine with a zonotope domain (one fresh noise symbol per hidden unit), proven sound in Lean; it was used
in a later run on 16 networks (Section~\ref{sec:res-100}) and on ACAS~Xu (Appendix~\ref{app:extras}).

\subsection{Proving a regret bound\texorpdfstring{$^{\dagger}$}{}}\label{sec:regret-method}
For classifiers we also prove a weaker theorem.
The margin of the network at an input is the difference between its largest and its second-largest output.
Take any input $x$ of the box, any $x'$ obtained from $x$ by rounding the inputs to float32 ($|x'_i - x_i| \le 2^{-23}$), and
any float32 evaluation $y$ of the network at $x'$.
The theorem states that the network's output for the class that the program chooses at $x'$ is at most $\varepsilon$ below the
network's largest output.
Following the program therefore loses at most $\varepsilon$ of the network's own score anywhere in the box, and program and
network can disagree only where the margin lies below $\varepsilon$.
We try $\varepsilon$ on the grid $J L/64$ for $J = 1, 2, \ldots$, where $L$ is the network's median margin over 1{,}000{,}000
uniform points, and report $\varepsilon^* = J L/64$ for the smallest $J$ proven.
A rule fixed in advance calls a network explained in the regret sense when $\varepsilon^* \le L/2$.
The box route reuses the boxes of Section~\ref{sec:prove-right} and keeps the undecided conditions of the program as linear
constraints.
The hidden-unit route cuts polytopes along the hidden units and the conditions of the program, and the kernel checks every leaf
through Farkas multipliers in exact rationals.
On one network per route, the kernel refused two deliberately corrupted versions of the certificate; for the box route these were
a weight changed in its last bit and an $\varepsilon$ of half the sampled worst regret.

\subsection{Refutation proofs, and proofs on data rows and cubes}\label{sec:prove-wrong}
The same engine proves the opposite claim on boxes where every evaluation prefers another answer.
The volume of these boxes is a kernel-checked lower bound on the disagreement: above 1\% we call a program \emph{proven wrong},
above 10\% \emph{clearly wrong}.
For clipped outputs the two thresholds are errors above 0.1 and above 0.5; on finite domains they are fractions of the inputs.
Row proofs count, in the kernel, the rows of a public table on which program and network agree or differ.
Cube proofs count the rows on whose whole cube of half-width 0.02 (1\% of the range of each feature) program and network agree.

\subsection{Exact proofs for one-layer transformers}\label{sec:tf-method}
The 27 transformers of the plan have one attention layer and no MLP block.
Ten more were added afterwards$^{\dagger}$: seven with one attention layer and a ReLU MLP block (some of them also with RMSNorm)
and three with two layers.
For the query token $q$ at read position $i$, the score of a head at position $j$ depends only on $(q, x_j, j)$.
The difference between the logit of the program's class and the logit of another class therefore has the sign of a sum
over positions of $\exp(\text{score})$ times a term of that position.
Over all sequences that the program maps to that class, the minimum of this difference is a shortest path over pairs of a
position and a state of the program, and dynamic programming finds the path.
Several heads are combined with one certified bound per head, and exponentials are enclosed by $(1 + a/2^m)^{2^m}$ and its
reciprocal.
The kernel runs one checker whose soundness is proven once; the definitions in the statement take about 60 lines of Lean.
The arithmetic is exact real arithmetic on the float32 weights, so float32 execution is not covered for transformers.
The translation from the Python program to the tables of the automaton lies outside the kernel and is checked by a separate
comparison.

\subsection{Models and conditions}\label{sec:conditions}
In the \emph{one-reply} condition, a model sees the weights as text, uses no tools, and gives one answer: a program and a
stated confidence from 0\% to 100\% that the program meets the target.
We call such an answer an \emph{explanation}.
An explanation is \emph{usable} when its program obeys the rules above, and \emph{silent} when it has no usable program.
Every usable program first meets a sampled search for counterexamples and then the prover.
It is then proven right, proven wrong, wrong by the sampled search alone, or \emph{undecided} when neither the prover nor the
search settled it within the budget.
The main study has three models, Claude Opus~5.6, Gemini~4 Argon and Gemini~3.1 Pro, each with two explanations per network,
the same prompt, the same effort setting and at most 64{,}000 output tokens.
The plan named Claude Fable~5.2 as the third model, but every call to it failed on its quota; Gemini~3.1 Pro came in by
amendment 5, before any of its explanations.
Ten more models were added later under the same conditions$^{\dagger}$ (Table~\ref{tab:readers} in Appendix~\ref{app:files});
two of them had fewer output tokens: our call layer capped gpt-oss-120b at 32{,}000, and the endpoint of Gemma 4 26B allowed at
most 32{,}768.
Of the models planned for the results added afterwards, no explanation of GPT-6.3 Astra arrived by its cut-off (0 of 200), and
the run of GLM-5.2 was stopped at 7 of 200 explanations, none of them counted (Appendix~\ref{app:deviations}).

In the \emph{loop} condition, Claude Opus~5.6 works in a sandbox that runs the network with numpy, within at most 25 runs,
8 submissions and \$8.
Each submission is checked first by the counterexample search and then by the prover, and failures come back to the model with
examples.
Each network left unproved by Claude Opus~5.6 then got one loop session with Gemini~4 Argon; 28 of the 34 planned sessions ran.
Two baselines without a language model go through the same prover: decision trees (CART) with at most 24 leaves \citep{cart},
and one linear rule per class.
A pilot study on 12 small networks came before the main study.

\subsection{Plan and additions}\label{sec:plan}
A timestamped plan fixed the suite, the targets, the prompt, the two conditions, the primary measure and the models of the main
study before any model saw a network; Gemini~3.1 Pro replaced the plan's third model by amendment 5
(Section~\ref{sec:conditions}).
The primary measure is the share of kernel-proven wrong explanations among the usable explanations stated with at least 80\%
confidence.
Seven amendments to the plan followed, called additions 1 to 7 in Appendix~\ref{app:deviations}; each records whether it came
before or after results were seen.
After the first results we added the regret theorem, a run with up to 10 million boxes per network, a retry of 16 networks with
one fixed program each and up to 2 million boxes, a loop without the run limit, a loop whose target is the cubes around data
rows, an averaged score in these cubes, a double count for the public tables, the ten transformers with a ReLU MLP block or two
layers, ten more models, a second wording of the confidence question, and a run with 128{,}000 output tokens for two models.
The second wording asks for the chance that an exact proof checker accepts the program.
Every analysis by model beyond the primary measure was also added afterwards: the AUROC, the classes of failure, the distances of
confident wrong explanations with their near-miss threshold, and the reply checks.
Results added afterwards carry the mark $\dagger$ in the text, tables and figures; Table~\ref{tab:hundred} gives the planned counts.

%% file: sec4_results.tex
\section{Results}\label{sec:results}

\subsection{Transformers: programs proven equal on every input}\label{sec:res-tf}
The 27 transformers cover 9 sequence tasks in 3 sizes each, such as the largest token, the majority bit or the running maximum
at every position (Appendix~\ref{app:extras} lists all nine); none of them errs on 4 million sampled sequences.
With each task's own program, the prover alone proves 24 of the 27 transformers equal to the program on every input, in 3 to 690
kernel seconds each.
The three counting transformers with two heads are proven only on part of their inputs: their heads write large opposite values
that cancel, and a bound per head cannot see the cancellation.

In the loop, Claude Opus~5.6 ran 25 sessions; the two other counting transformers with two heads were not given to it.
Twenty-four sessions ended with a program proven equal to the transformer on every input, each at its first submission, so the
loop proved exactly the transformers that the prover can handle with the true program.
In one reply from the weights, Gemini~3.1 Pro gave 25 explanations proven right and 26 proven wrong out of its 54, and 21 of the
26 are wrong on more than 10\% of the inputs.
Claude Opus~5.6 gave 12 explanations proven right and reached the token limit without a program in 42.
Gemini~4 Argon gave 2 explanations proven right and no program in 51.
One of the 26 wrong explanations is exactly the right rule with its two answers swapped; the others follow a wrong rule
(Appendix~\ref{app:extras}).

With the tasks' own programs, the prover also proves seven one-layer transformers with a ReLU MLP$^{\dagger}$, some of them
with RMSNorm, equal to their programs on every input, in 55 to 58{,}010 kernel seconds.
None of the three two-layer transformers$^{\dagger}$ is proven: for the second layer the cheapest sound bound is about 30 times too loose for
a normally trained transformer (Appendix~\ref{app:extras}).
Only the 27 attention-only transformers were given to language models.

\subsection{Feedforward networks: proofs succeed up to input dimension 4}\label{sec:res-100}

\begin{table}[tb]
  \centering\small
  \caption{Networks proven under the plan, by group and input dimension.
    ``Planted rule'' is the control group; the other networks come from public tables, simulations and reinforcement learning.
    A session stopped by a safety filter or by a crash of our translator does not count as finished (one network each, both with
    a planted rule).
    Every network proven from a one-reply explanation was also proven by the loop.
    For every proven network, the shortest proven program is at least three times shorter than the network (without a planted
    rule: at least 10.7 times); single programs given in one reply can be less short, and for one network with a planted rule,
    three of them are slightly longer than the network.
    Results added afterwards are not counted here.}
  \label{tab:hundred}
  \begin{tabular}{@{}llrrr@{}}
    \toprule
    group & input dimension & networks & loop finished & proven \\
    \midrule
    planted rule & 2 & 8 & 8 & 8 \\
    planted rule & 3 & 7 & 7 & 7 \\
    planted rule & 4 & 2 & 1 & 1 \\
    planted rule & 5 to 8 & 13 & 12 & 8 \\
    \addlinespace
    no planted rule & 2 & 25 & 25 & 25 \\
    no planted rule & 3 & 5 & 5 & 4 \\
    no planted rule & 4 & 15 & 15 & 10 \\
    no planted rule & 5 to 8 & 25 & 25 & 1 \\
    \bottomrule
  \end{tabular}
\end{table}

For the 70 networks without a planted rule, programs were proven for 40, against the plan's target of 20
(Table~\ref{tab:hundred}).
Success falls with the input dimension: all 25 networks of dimension 2 are proven, 4 of 5 of dimension 3, 10 of 15 of dimension 4,
and 1 of 25 of dimension 5 to 8 (Figure~\ref{fig:inputs}).
In the control group, 24 of the 28 finished sessions ended with a proof.

\begin{figure}[tb]
  \centering
  \includegraphics{fig2}
  \caption{Networks without a planted rule proven, by input dimension (share of the finished networks; counts in or beside the
    segments).
    Dark blue: proven at the original target in the planned runs; hatched light blue: the same target in later runs$^{\dagger}$
    (a larger volume budget, an every-point bound); hatched aqua: only a regret bound within half the network's median
    margin$^{\dagger}$ (Section~\ref{sec:res-regret}); for these eight networks, program and network may differ on at most 26\% of
    the box; grey: neither.}
  \label{fig:inputs}
\end{figure}

The proven programs are short: the networks are 10.7 to 7{,}531 times longer than their shortest proven program, with a median
of 217.
The acrobot policy of Figure~\ref{fig:idea} has 12{,}065 digits; on 99\% of its box the program reads ``torque $+1$ when the
angular velocity of the second joint lies above a gently curved function of the angular velocity of the first joint, shifted
slightly by both joint angles, and torque $-1$ otherwise; the zero-torque action is never chosen'' (12 digits).
A pendulum policy trained by reinforcement learning becomes a wedge with piecewise-linear edges: 44 digits against 100{,}713.
A mountain-car policy from dynamic programming needs a polyline with 14 vertices, 68 digits against 99{,}229; the polyline is
short, but it traces a boundary instead of explaining the policy.

Without a language model, the same prover proves decision trees on 2 of 98 networks and linear rules on none; 13 linear rules
pass the search but are not proven.
The planned loops with Gemini~4 Argon proved none of the networks left unproved.
Of the 30 networks without a planted rule that stayed unproved, 16 have a submitted program within 1\% of the network on sampled
points (for the regression network among them: no sampled error above 0.1), 13 of them of dimension 5 to 8, and the other 14
have no such program.
For six of the 16, the program already disagrees with its network on 0.80\% to 0.88\% of the volume on samples, so a proof may
leave only 0.1\% to 0.2\% of the volume undecided (Appendix~\ref{app:extras}).

Three later runs$^{\dagger}$ tried the networks left unproved (Appendix~\ref{app:extras}).
A loop without the run limit reached 24 of the 34 networks before the cutoff and proved none, and a budget of 10 million boxes
ran on 7 of the 19 qualifying networks and proved none.
A retry of the 16 networks with a close program, each with one program fixed in advance and up to 2{,}000{,}000 boxes, proved one
more network of dimension 5 with the planned theorem, so 2 of the 25 networks of dimension 5 to 8 are proven at the original
target; the zonotope engine of Section~\ref{sec:prove-right} proved none of the other 15.
A third network of that group, a regression, reaches its original target through the every-point bound of
Section~\ref{sec:res-regret}, so Figure~\ref{fig:inputs} shows 3 of the 25 at the original target, 2 of them from later runs.

\subsection{Regret bounds cover more networks\texorpdfstring{$^{\dagger}$}{}}\label{sec:res-regret}
The regret theorem covers networks for which no volume bound was proven (Table~\ref{tab:regret} in Appendix~\ref{app:extras}).
Of the 16 networks with a program within 1\% but no volume proof, 11 have a regret proof checked by the kernel and replayed:
ten classifiers and the regression network.
For the regression network, the hidden-unit route proves the original target, an error of at most 0.1 at every point, which the
prover of the main study could not reach.
Eight of the ten classifiers are explained in the regret sense; the other two have $\varepsilon^*$ of $0.531\,L$ and
$0.906\,L$.
Among the 13 networks of dimension 5 to 8 that had a close program, the later theorems cover 9: seven by a regret bound within
$L/2$, the regression network by its every-point bound, and one by the volume theorem with the larger budget, whose regret bound of
$0.531\,L$ lies above the $L/2$ threshold.
For one of the seven, the theorem is stated for the program's syntax tree, because the lemma that equates it with the readable
program did not close (Table~\ref{tab:regret}).

A regret bound is a weaker statement than agreement on 99\% of the volume.
Program and network may differ wherever the margin lies below $\varepsilon^*$; for the ten proven classifiers this region fills
10\% to 47\% of the box (sampled), and for the eight networks that only a regret bound within $L/2$ covers it fills at most 26\%.
The 40 networks proven in the main study all have a regret proof as well; 31 of them are explained in the regret sense, with a
median $\varepsilon^*$ of $19.5/64$ of their median margin.
The hidden-unit route proves bounds within $L/64$ of the true worst regret, while the worst regret among 1{,}000{,}000 random
samples is far lower, so the regions where the program loses most are thin (Appendix~\ref{app:extras}).
For five of the 16 networks no theorem was obtained; Appendix~\ref{app:extras} gives the reasons.

\subsection{How often explanations are wrong, and whether the model says so}\label{sec:res-wrong}

\def\tabletworows{%
    \multicolumn{12}{@{}l}{\emph{current proprietary models}} \\
    Claude Opus 5.6 & 79 & 47 & 4 & 26 & 44 & 33 & 0.999 & 98 & 0 & 1 & 0.0 [0.0, 3.8] \\
    Claude Sonnet 5.6$^{\dagger}$ & 70 & 86 & 2 & 17 & 25 & 70 & 0.978 & 68 & 0 & 1 & 0.0 [0.0, 5.3] \\
    Claude Haiku 5.5$^{\dagger}$ & 19 & 154 & 1 & 9 & 17 & 145 & 0.977 & 12 & 0 & 1 & 0.0 [0.0, 24.2] \\
    Gemini 4 Neon$^{\dagger}$ & 26 & 0 & 0 & 2 & 172 & 0 & -- & 28 & 0 & 0 & 0.0 [0.0, 12.1] \\
    Gemini Helium$^{\dagger}$ & 24 & 0 & 0 & 3 & 173 & 0 & -- & 27 & 0 & 0 & 0.0 [0.0, 12.5] \\
    Gemini 4 Carbon$^{\dagger}$ & 16 & 0 & 0 & 0 & 184 & 0 & -- & 16 & 0 & 0 & 0.0 [0.0, 19.4] \\
    \addlinespace
    \multicolumn{12}{@{}l}{\emph{open-weights models}} \\
    Gemma 4 26B$^{\dagger}$ & 5 & 3 & 137$^{\S}$ & 3 & 49 & 132 & 0.789 & 124 & 106 & 116 & 85.5 [78.2, 90.6] \\
    gpt-oss-120b$^{\dagger}$ & 4 & 54 & 39 & 3 & 100 & 87 & 1.000$\ddagger$ & 29 & 20 & 22 & 69.0 [50.8, 82.7] \\
    DeepSeek V4.1 Flash$^{\dagger}$ & 15 & 5 & 17 & 28 & 135 & 20 & 0.945 & 48 & 5 & 6 & 10.4 [4.5, 22.2] \\
    \addlinespace
    \multicolumn{12}{@{}l}{\emph{older models}} \\
    Claude Sonnet 5.5$^{\dagger}$ & 38 & 95 & 2 & 11 & 54 & 77 & 0.996 & 29 & 0 & 0 & 0.0 [0.0, 11.7] \\
    Gemini 4 Argon & 52 & 0 & 4 & 10 & 134 & 2 & 0.721$\ddagger$ & 66 & 2 & 4 & 3.0 [0.8, 10.4] \\
    Gemini 3.1 Pro & 31 & 10 & 142 & 13 & 4 & 113 & 0.836 & 184 & 106 & 140 & 57.6 [50.4, 64.5] \\
    Gemini 3.8 Flash$^{\dagger}$ & 27 & 0 & 86$^{\S}$ & 9 & 76 & 60 & 0.841 & 121 & 59 & 85 & 48.8 [40.0, 57.6] \\}
\begin{table}[tb]
  \centering\scriptsize
  \caption{One-reply explanations of the 100 networks by model (200 per model; rows in the order of
    Figure~\ref{fig:confidence}): current proprietary models, open-weights models, then older models.
    $\dagger$: model added after the first results, under the same conditions (output tokens: at most 32{,}000 for gpt-oss-120b,
    32{,}768 for Gemma 4 26B).
    Right: proven right.
    Wrong: proven wrong or refuted by the sampled search, split by the stated confidence; the kernel-proven count is a lower bound
    (Appendix~\ref{app:deviations}).
    Undecided: neither proven nor refuted. Silent: no usable program.
    AUROC$^{\dagger}$: the probability that a random right explanation states a higher confidence than a random wrong one; --: not
    defined; $\ddagger$: it rests on fewer than five right or fewer than five wrong explanations.
    Last four columns: the number $n$ of usable explanations stated with a confidence of at least 80\%, how many of them are
    kernel-proven wrong and how many are wrong by any criterion, and the share kernel-proven wrong with its Wilson 95\% interval
    (the primary measure).
    \S: further explanations fit none of the classes (a wrong program without a stated confidence): two of Gemini~3.8 Flash and
    three of Gemma 4 26B.}
  \label{tab:models}
  \setlength{\tabcolsep}{2.6pt}
  \begin{tabular}{@{}lrrrrrrr@{\hspace{10pt}}rrr@{\hspace{8pt}}l@{}}
    \toprule
    model & right & \multicolumn{2}{c}{wrong, stated} & undecided & silent & kernel- & AUROC & \multicolumn{4}{c}{confident usable explanations ($\ge 80\%$)} \\
    \cmidrule(lr){3-4}\cmidrule(l){9-12}
     & & & & & & proven & & & \multicolumn{2}{c}{wrong} & kernel-proven \\
    \cmidrule(lr){10-11}
     & & $<50\%$ & $\ge 50\%$ & & & wrong & & $n$ & kernel & any & share, \% \\
    \midrule
    \tabletworows
    \bottomrule
  \end{tabular}
\end{table}

All but five explanations fall into one of five classes (Table~\ref{tab:models} and Figure~\ref{fig:confidence}b): right; wrong
with a stated confidence below 50\%; wrong with 50\% or more; undecided; silent.
The classes were defined after the first results$^{\dagger}$; the five exceptions are wrong programs without a stated confidence.
All four Claude models state a confidence below 50\% for almost every wrong explanation: Claude Haiku~5.5 for 154 of its 155,
Claude Sonnet~5.5 for 95 of 97, Claude Sonnet~5.6 for 86 of 88, and Claude Opus~5.6 for 47 of 51.
No model of another maker does so reliably.
Google's seven models split into three that mostly state 50\% or more on their wrong explanations (Gemini~3.1 Pro, Gemini~3.8
Flash, Gemma 4 26B) and four that mostly return no usable program (the Gemini~4 models, Gemini Helium).
gpt-oss-120b states less than 50\% for 54 of its 93 wrong explanations.
DeepSeek V4.1 Flash is silent in 135 of 200 explanations: 93 end at the token limit, and 42 give programs that break the rules,
37 of them stated with at least 80\%.
Among the confident usable explanations of the four silent Google models, 2 are kernel-proven wrong and 4 wrong by any criterion,
all of them Gemini~4 Argon's; Gemini~4 Carbon, Gemini~4 Neon and Gemini Helium have none at 64{,}000 output tokens.
With 128{,}000 output tokens, in a run on 30 networks$^{\dagger}$, Carbon and Neon give a usable program in 8 and 9 of 30
explanations, and one Neon explanation is kernel-proven wrong at a stated confidence of 95\% (Appendix~\ref{app:extras}).

On the primary measure, no confident usable explanation of the four Claude models is kernel-proven wrong (0 of 98, 68, 12 and
29; Wilson upper limits 3.8\%, 5.3\%, 24.2\% and 11.7\%), and none of Gemini~4 Carbon, Gemini~4 Neon and Gemini Helium (0 of 16,
28 and 27; upper limits 19.4\%, 12.1\% and 12.5\%).
The share is 3.0\% for Gemini~4 Argon, 10.4\% for DeepSeek V4.1 Flash, and between 48.8\% and 85.5\% for Gemini~3.1 Pro,
Gemini~3.8 Flash, gpt-oss-120b and Gemma 4 26B.
Counted by any criterion, including refutation by the sampled search, Claude Opus~5.6, Claude Sonnet~5.6 and Claude Haiku~5.5
have one confident wrong explanation each, at sampled disagreements of 1.77\%, 1.13\% and 1.21\% of the box against the 1\%
allowed; under the second wording (below), one more of Claude Sonnet~5.6 disagrees on 8.9\%.
Gemini~3.1 Pro has 140 of 184 confident wrong explanations and Gemini~3.8 Flash 85 of 121.
On box targets, the median disagreement of the confident wrong explanations is 46.2\% to 59.2\% for Gemini~3.1 Pro, Gemini~3.8
Flash and Gemma 4 26B, 32.0\% for gpt-oss-120b and 47.3\% for DeepSeek V4.1 Flash.
With a threshold that we set after seeing these data$^{\dagger}$, a sampled disagreement of at most 3\%, the confident wrong
explanations on box targets within the threshold are 1 of 1 for each of the three Claude models, 8 of 122 for Gemini~3.1 Pro, 9
of 74 for Gemini~3.8 Flash, 1 of 4 for Gemini~4 Argon, and none for gpt-oss-120b, Gemma 4 26B and DeepSeek V4.1 Flash
(Table~\ref{tab:offby}).
All 11 one-reply explanations stopped by a safety filter are Claude's: 3 of Claude Opus~5.6 and 5 of Claude Sonnet~5.6 in the
main study, 1 and 2 under the second wording; they count as silent and lie outside the confident counts.

\begin{figure}[tbp]
  \centering
  \includegraphics{fig3}
  \caption{Thirteen models, 200 one-reply explanations each, grouped as in Table~\ref{tab:models}.
    (a) Stated confidence of right explanations (circles, upper band) and of wrong ones (triangles, lower band); the vertical
    position inside a band is random jitter, and dark ticks mark the medians.
    Five wrong explanations without a stated confidence (two of Gemini~3.8 Flash, three of Gemma 4 26B) are left out of (a).
    (b) The same explanations by class, with the AUROC on the right.
    $\dagger$: model added after the first results; $\ddagger$: the AUROC rests on fewer than five right or fewer than five wrong
    explanations.
    Darker lines separate the makers.}
  \label{fig:confidence}
\end{figure}

The AUROC$^{\dagger}$ of stated confidence lies between 0.977 and 0.999 for the Claude models and between 0.721 and 0.841 for the
three older Gemini models; it is 0.789 for Gemma 4 26B and 0.945 for DeepSeek V4.1 Flash, and it is not defined for Gemini~4
Carbon, Gemini~4 Neon and Gemini Helium, which have no wrong usable explanation.
We define a model's accuracy as the share of its 200 explanations proven right.
Over the ten models with a defined AUROC, the rank correlation of AUROC with accuracy is 0.067 (exact permutation test,
$p = 0.865$); without the two AUROC values that rest on fewer than five explanations of one kind (gpt-oss-120b and Gemini~4
Argon), it is 0.762 ($p = 0.037$, eight models).
With so few models, the data cannot show whether more accurate models flag their errors more reliably.
Low accuracy does not prevent low stated confidence on errors: Claude Haiku~5.5 is right in 19 of 200 explanations and states
less than 50\% for 154 of its 155 wrong ones.

The reply checks$^{\dagger}$ look at these low-confidence replies.
For each Claude model, we drew 20 wrong explanations with a stated confidence of 0\% to 4\% by a rule fixed before any reply was
read, and an AI tool sorted the replies by a written rule into honest attempts, placeholders (a rule chosen without reading the
weights) and other replies.
The 20 replies of Claude Opus~5.6 are 19 honest attempts, no placeholder and 1 other reply; those of Claude Sonnet~5.6 are 15, 4
and 1; those of Claude Sonnet~5.5 are 15, 2 and 3; those of Claude Haiku~5.5 are 7, 12 and 1.
For Claude Haiku~5.5, low stated confidence thus mostly accompanies a placeholder.
The other models added afterwards had fewer than 20 such replies.
Low confidence is also not a sign of good calibration: in the pilot study, the two wrong explanations of Claude Opus~5.6 stated
94\% and 95\%.
A separate AI agent read 12 wrong replies of Gemini~3.1 Pro stated at 95\% or more: none hedges, and several claim exactness.

Under the second wording of the confidence question$^{\dagger}$ (Section~\ref{sec:plan}), the pattern is the same on 30 networks
(Appendix~\ref{app:extras}); there, 1 of the 15 confident usable explanations of Claude Opus~5.6 is kernel-proven wrong (stated at
91\%), so the zero of the main study does not carry over to every wording.

The AI tools used for this work come from one of the makers whose models are compared here.
Several choices limit the effect of this on the comparison.
Every verdict of right or wrong comes from Lean's kernel or from the sampled search, and the labels of the reply checks are the
only judgments made by an AI tool.
The prompt, the settings and the primary measure were fixed before any explanation was seen, and the conditions were the same
for all models apart from the output-token limits of two of them (Section~\ref{sec:conditions}).
The counts of every model are given in Table~\ref{tab:models}, and the released material
(Table~\ref{tab:material}) lets anyone repeat them.
These choices do not exclude, for example, a prompt that happens to suit some models better than others.
A separate AI agent recomputed an earlier snapshot of the tables by model from the raw replies, and the numbers of the main study
were checked claim by claim against the raw files; these checks use tools of the same maker.

%% file: sec4b_results.tex
\subsection{Disagreement regions are small but lie on controller trajectories}\label{sec:res-maps}
For 93 of the 148 proofs of agreement on a share of the volume, counted over networks and explanations, we also list the regions
where program and network may differ.
Fifty-three of these maps are Lean theorems with an explicit list of regions; 40 are computed from the certificate, because the
tree is too large to state.
On a million sampled points per map, no disagreement between program and network lies outside the map.
In closed loop, with 38 proven controllers and 1{,}000 episodes each, the maps fill about 1\% of the box but hold 0.4\% to 57\%
of the visited states, because trajectories run along the surfaces where a controller switches its action.
Program and network choose differently at 0.02\% to 11\% of the visited states, always inside the map.
With the program in control instead of the network, the success rate is higher for 8 controllers, equal for 25 and lower for 5;
on the pendulum network of Figure~\ref{fig:map}, for example, one program succeeds in 85.7\% of the episodes against 96.4\% for
the network.

\begin{figure}[tb]
  \centering
  \includegraphics{fig4}
  \caption{A pendulum swing-up controller (a network imitating a dynamic-programming policy, torques $\pm 0.9$) with the
    kernel-checked map of its loop program.
    Shading: the network's choice on a grid evaluated in float64 (white corners: no torque).
    Black: the 465 regions of the kernel-checked list (104 whole boxes, 361 boxes with strips), at most 0.974\% of the box;
    outside them program and network agree exactly.
    Green: one episode of 500 steps under the network from angle 2.9\,rad at rest; the pendulum balances along a strip of the
    map (b); 26 of its visited states lie in the map, and program and network differ on 23 of them.}
  \label{fig:map}
\end{figure}

Figure~\ref{fig:map} shows the effect for the loop program of a pendulum controller whose balancing state lies on a boundary where
the network switches torque.
Over its 1{,}000 episodes, 10.93\% of the visited states lie in the map, and program and network choose differently at 10.68\% of
all visited states.
With the network in control, 96.4\% of the episodes reach and hold the upright state; with this program in control, all of them
do.

\subsection{Agreement on the box need not hold on the data}\label{sec:res-rows}
A program proven to agree on 99\% of the box can disagree with its network on most data rows (Table~\ref{tab:rows} in
Appendix~\ref{app:extras} gives the kernel-checked row counts).
For spambase, 3{,}008 of the 4{,}601 rows differ, because min-max scaling puts the data into a small corner of the box.

In a later run$^{\dagger}$, we therefore proved agreement around the data: the target is the whole cube of half-width 0.02 around
every row.
Of the 28 networks with a session (30 were planned), 3 were proven: a regression of input dimension 8 (energy efficiency; 761 of
768 row cubes), a regression of dimension 6 (900 of 908) and the banknote classifier of dimension 4 (1{,}359 of 1{,}372).
Several networks of low dimension narrowly miss 99\% because single rows sit on the class boundary, for example iris with 147 of
150 rows and haberman with 299 of 306.
Other half-widths were planned but not run (Appendix~\ref{app:deviations}), so we do not know how the result depends on the
half-width; a softer score$^{\dagger}$ is in Appendix~\ref{app:extras}.

\subsection{Public networks}\label{sec:res-public}
\paragraph{ACAS Xu.}
ACAS~Xu is a set of networks that advise an aircraft how to avoid a collision \citep{acasxu}.
Claude Opus~5.6 worked on it in five loop sessions without being told which system it was explaining; its safety filter stopped
two of them, and the three finished sessions recognised the system and rebuilt the geometry of the encounter.
Their best programs disagree with the network on 3.84\% to 5.24\% of the box (sampled); by our estimates, a 99\% theorem would need
3 to $6 \times 10^{13}$ boxes (Appendix~\ref{app:extras}).
On sampled points, the three programs keep the left-right symmetry at 59\% to 80\% of their own turn advisories, 2 to 10
percentage points more often than their networks (57\% to 71\% for the same three); the nine networks for the previous advisory ``clear of conflict''
keep it at 57\% to 82\% of the points where they advise a turn.
For five of these networks we prove a lower bound on the volume where the symmetry provably breaks: $1.33 \times 10^{-8}$ to
$1.18 \times 10^{-3}$ of the box, against sampled asymmetric shares of 0.04\% to 7.4\%; the bound is loose because a box counts
only together with its mirror (Appendix~\ref{app:extras}).
The violation itself was observed before \citep{exactline, syrenn, caisar, aimos}, but we found no kernel-checked volume of it.

\paragraph{Two public controllers.}
For the cart-pole controller of VNN-COMP \citep{vnncomp}, the best program disagrees on 0.43\% of the box (sampled) but was not
proven within the budget.
In the usual input wiring of Gym \citep{gym} the network balances for 159 steps on average; with the sign of its first input
flipped, it balances in every one of 1{,}000 episodes, so its input convention differs from Gym's.
The second planned public network, a lunar-lander controller of input dimension 8 from the same benchmark, was not explained: all
8 submissions of one loop session of Claude Opus~5.6 were refuted by the search, at 3.1\% to 3.2\% sampled disagreement
(Appendix~\ref{app:extras}).

%% file: sec5_discussion.tex
\section{Discussion}\label{sec:discussion}
Within the limits of this study, the two questions of the introduction have answers.
Provable explanations reach one-layer transformers and feedforward networks of input dimension up to 4, and rarely more.
The cause lies as much in the geometry of box covers as in the models: 16 of the 30 unproved networks without a planted rule have a
program within 1\% of the network on samples.
The weaker regret bound covers 7 of the 13 such networks of dimension 5 to 8, at the price of regions where program and network
may differ.

Confident explanations given without a check are often wrong, and how often depends strongly on the model: the share on the
primary measure is zero for the four Claude models and for Gemini~4 Carbon, Gemini~4 Neon and Gemini Helium, and reaches 85.5\%
for Gemma 4 26B.
Stated confidence does not replace a check even where it separates right from wrong explanations well, because low confidence can
accompany a placeholder and because the zero of the main study did not hold under a second wording of the question.
For evaluation, the results suggest scoring explanations by proof where a proof is feasible and reporting refutations by sampling
separately.
For interpretability, a program proven on most of the volume still has to be checked where the data and the trajectories lie.
Useful next steps are tighter enclosures for networks of dimension 5 and more, proofs for deeper transformers, and the same
comparison under further wordings and with more explanations per model.

%% file: sec5_limits.tex
\section{Limitations}\label{sec:limits}
\begin{itemize}[leftmargin=*, itemsep=3pt, topsep=2pt]
  \item \emph{Memory.} Explanations of well-known public networks can draw on memory; the ACAS~Xu sessions named the system.
  \item \emph{Transformers.} The results cover one layer, with explanations by language models only for attention-only
    transformers, and they hold in exact real arithmetic, not for float32 execution.
  \item \emph{Brevity is not insight.} A short proven program can trace a boundary without explaining it, as the mountain-car
    polyline of Section~\ref{sec:res-100} does.
  \item \emph{Output limits.} Most explanations of the Gemini~4 models and of Gemini Helium end without a program within 64{,}000
    output tokens, so the statement that Gemini~4 Carbon, Gemini~4 Neon and Gemini Helium make no confident false claim holds at
    that limit only; with 128{,}000 tokens, one Neon explanation was proven wrong.
  \item \emph{Sample sizes.} The comparison rests on thirteen models: four from Anthropic, seven from Google, one from OpenAI and %
    one from DeepSeek. Several zeros of Table~\ref{tab:models} rest on 12 to 29 confident explanations, with Wilson upper limits up
    to 24.2\%.
  \item \emph{Our errors.} A resource limit that stopped Lean's threads left 59 refutation runs of the main study unfinished; they
    were repeated later (Appendix~\ref{app:deviations}). We first read the input convention of the cart-pole controller as a flaw,
    until a separate check of the wiring corrected us.
\end{itemize}

%% file: sec6_trust.tex
\section{Trust and reproduction}\label{sec:trust}

\paragraph{What a reader must trust.}
The trusted base is Lean's kernel, Mathlib's real numbers and its volume (Lebesgue measure), and about 15 short definitions in the
theorem statements; a tool collects them from each statement.
Two translation steps lie outside the kernel, and a separate script checks each of them: from the Python program to the Lean
program for the feedforward networks, and from the Python program to the tables of the automaton for the transformers.
A result counts only after leanchecker has replayed its modules, and deliberately corrupted certificates were refused.

The material of this paper is at \url{https://doi.org/10.5281/zenodo.25787974}.
Its first archive is a benchmark for testing a new model: it holds the 100 networks without their registry of tasks and planted
rules (the registry is in the second archive), the prompts exactly as sent, the code for querying models, verdicts and scoring, the
Lean sources of the libraries, and the reference results of the thirteen models. %

\paragraph{Cost.}
Model calls cost \$1{,}422 in the main study and about \$1{,}080 for the results added afterwards; cloud machines cost about \$60
and \$70, and the pilot study about \$80.
In total, model calls and cloud machines cost about \$2{,}710; the AI tools used for the work are not included.

%% file: appendix.tex
\appendix

\section{Material, networks and models}\label{app:files}
The material of this paper is at \url{https://doi.org/10.5281/zenodo.25787974}; Table~\ref{tab:material} shows where each kind of
evidence lies in it.
\begin{table}[h]
  \centering\footnotesize
  \caption{Where the evidence lies in the material.}
  \label{tab:material}
  \begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{6.2cm}@{}}
    \toprule
    evidence & archive: folders and files \\
    \midrule
    the 100 networks with their registry of tasks, planted rules and sources; the specification of the suite; the simulators;
      the 30 public tables; the 37 transformers & \file{02_networks.tar.gz}: \file{nets2/} (registry in \file{nets2/private/}),
      \file{SUITE2.json}, \file{SIMULATORS2.md}, \file{data2/}, \file{tf/models/} \\
    the benchmark for testing a new model: the networks without the registry, the prompts as sent, the code for querying models,
      verdicts and scoring, the Lean sources of the libraries, the reference results of the thirteen models &
      \file{01_benchmark.tar.gz}: \file{bench/} (\file{code/}, \file{lean/}, \file{nets/}, \file{prompts/}, \file{results/}) \\
    all replies: the 2,600 one-reply explanations, the 210 of the second wording and the 60 with 128{,}000 output tokens &
      \file{03_readings_and_verdicts.tar.gz}: \file{readings/condition_A/}, \file{readings/second_wording/},
      \file{readings/tokens128k/} \\
    verdicts, wrong-prover lines, loop sessions with their programs, row and cube scores, tables & \file{03_readings_and_verdicts.tar.gz}:
      \file{results2/}, \file{results3/} \\
    maps and closed-loop data; transformer results and programs; ACAS~Xu maps; the later runs on 16 networks; the regret results &
      \file{03_readings_and_verdicts.tar.gz}: \file{map/}, \file{tf/results}, \file{tf/programs}, \file{eng6/maps},
      \file{stage3/part1}, \file{stage3/regret} \\
    the frozen plans and the list of deviations as cleaned copies (with the old and the new checksums), the ledger, the code of the
      provers and of the pipeline, the scripts of the tables and figures & \file{04_plans_and_code.tar.gz}: the plans,
      \file{DEVIATIONS.md}, \file{CLEANING.md}, \file{LEDGER.md}, \file{code/}, \file{code2/}, \file{code3/}, \file{paper/scripts/} \\
    the Lean texts of the theorems & the six archives from \file{05_lean_libraries.tar.gz} to \file{10_lean_rows_cubes.tar.gz} \\
    how to use the material; the licences; a checksum of every file & \file{README.md}, \file{LICENSE-Apache-2.0.txt},
      \file{LICENSE-CC-BY-4.0.txt}, \file{MANIFEST.sha256} \\
    \bottomrule
  \end{tabularx}
\end{table}

File names and Appendix~\ref{app:deviations} use the project's own names: stage one is the pilot study, stage two the main
study, stage three (with its parts and additions) the results added afterwards, and an arm a further run.
Table~\ref{tab:ids} names the networks of the text, and Table~\ref{tab:readers} lists the models.

\begin{table}[h]
  \centering\footnotesize
  \caption{Networks named in the text.}
  \label{tab:ids}
  \begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{6.2cm}>{\raggedright\arraybackslash}X@{}}
    \toprule
    network in the text & identifier \\
    \midrule
    acrobot policy (Figure~\ref{fig:idea}) & n007 \\
    pendulum swing-up controller (Figure~\ref{fig:map}) & n010 \\
    pendulum policy from reinforcement learning (wedge) & n051 \\
    mountain-car policy from dynamic programming (polyline) & n005 \\
    control networks without a finished session & n028 (translator crash), n080 (safety filter) \\
    public tables of Table~\ref{tab:rows} & iris n023, breast-w n039, haberman n009, wine n037, wdbc n073, parkinsons n060,
      wilt n044, spambase n050, banknote n066 \\
    regressions proven in the cubes & energy efficiency n093 (eight inputs), n034 (six inputs) \\
    \bottomrule
  \end{tabularx}
\end{table}

\begin{table}[h]
  \centering\footnotesize
  \caption{Models and their ids. $\dagger$: added after the first results.
    Groups as in Table~\ref{tab:models}: Gemini~4 Argon is grouped with the older models because one web source says that it was
    retired on 15 December; it still answers under its own name, and this grouping was fixed after its explanations were known.}
  \label{tab:readers}
  \begin{tabularx}{\linewidth}{@{}ll>{\raggedright\arraybackslash}X@{}}
    \toprule
    model & model id & role \\
    \midrule
    Claude Opus 5.6 & \file{claude-opus-5-6} & one-reply explanations; loop sessions \\
    Claude Sonnet 5.6$^{\dagger}$ & \file{claude-sonnet-5-6} & one-reply explanations \\
    Claude Sonnet 5.5$^{\dagger}$ & \file{claude-sonnet-5-5} & one-reply explanations \\
    Claude Haiku 5.5$^{\dagger}$ & \file{claude-haiku-5-5} & one-reply explanations \\
    Gemini 3.1 Pro & \file{gemini-3.1-pro-preview} & one-reply explanations \\
    Gemini 3.8 Flash$^{\dagger}$ & \file{gemini-3.8-flash} & one-reply explanations \\
    Gemini 4 Argon & \file{gemini-4-argon} & one-reply explanations; loop sessions for networks left unproved \\
    Gemini 4 Carbon$^{\dagger}$ & \file{gemini-4-carbon} & one-reply explanations; 30 explanations with 128{,}000 output tokens \\
    Gemini 4 Neon$^{\dagger}$ & \file{gemini-4-neon} & one-reply explanations; 30 explanations with 128{,}000 output tokens \\
    Gemini Helium$^{\dagger}$ & \file{gemini-helium} & one-reply explanations \\
    gpt-oss-120b$^{\dagger}$ & \file{openai/gpt-oss-120b-maas} & one-reply explanations (at most 32{,}000 output tokens) \\
    GPT-6.3 Astra$^{\dagger}$ & \file{gpt-6.3-astra} & planned; no explanation by the cut-off (0 of 200) \\
    DeepSeek V4.1 Flash$^{\dagger}$ & \file{deepseek-ai/deepseek-v4.1-flash-1017-maas} & one-reply explanations \\
    Gemma 4 26B$^{\dagger}$ & \file{google/gemma-4-26b-a4b-it-maas} & one-reply explanations (at most 32{,}768 output tokens) \\
    GLM-5.2$^{\dagger}$ & \file{zai-org/glm-5.2-maas} & planned; stopped at 7 of 200 explanations, none counted (3 to 4 calls at a time) \\
    Claude Fable 5.2 & \file{claude-fable-5-2} & planned; every call failed on its quota \\
    Grok 4.7 & -- & not available (organisation policy) \\
    \bottomrule
  \end{tabularx}
\end{table}

\section{Secondary counts and the runs added afterwards}\label{app:extras}

\paragraph{Loop without the run limit$^{\dagger}$.}
This run reached 24 of the 34 networks left unproved by the first loop run before the cutoff and proved none of them.
Fourteen sessions ended at the cost limit of \$8 and 10 with no submissions left, after up to 428 runs, so removing the run
limit did not rescue these networks within the same money.
The run cost \$155.84.

\paragraph{Larger proof budget$^{\dagger}$.}
The budget rose from 1.5 million to 10 million boxes and from 900\,s to 7{,}200\,s of search.
By the cutoff it ran for 7 of the 19 qualifying networks and proved none.
For the six classifiers, the unproved share of the volume left at the end lies between 1.55\% and 45.0\%; for the one
regression network, the search gave up without a share.

\def\partonerows{%
    n058 & 5 & 3 $\times$ 24 & yes & proven with version 5 at 1{,}948{,}051 boxes; the zonotope reaches the target at 1.22\,M & target at 1.31\,M \\
    n015 & 3 & 2 $\times$ 32 & no & 4.95\% (zonotope, 0.37\,M, time limit) & 1.03\% (2.01\,M) \\
    n013 & 4 & 2 $\times$ 100 & no & translated program too large to evaluate & -- \\
    n057 & 4 & 2 $\times$ 100 & no & 3.90\% (version 5, 1.53\,M, time limit) & 5.45\% (0.49\,M, time limit) \\
    n046 & 5 & 2 $\times$ 32 & no & 51.55\% (version 5, 0.80\,M, time limit) & 30.17\% (0.70\,M, time limit) \\
    n047 & 5 & 1 $\times$ 16 & no & 14.57\% (zonotope, 2.02\,M) & 10.37\% (2.01\,M) \\
    n052 & 5 & 2 $\times$ 32 & no & 2.93\% (zonotope, 2.00\,M) & 3.01\% (2.01\,M) \\
    n095 & 5 & 1 $\times$ 16 & no & 86.19\% (version 5, 1.76\,M, time limit) & 87.25\% (1.24\,M, time limit) \\
    n008 & 6 & 2 $\times$ 100 & no & 20.67\% (version 5, 2.00\,M) & 31.28\% (0.19\,M, time limit) \\
    n025 & 6 & 2 $\times$ 100 & no & 23.43\% (version 5, 2.02\,M) & 24.32\% (0.67\,M, time limit) \\
    n034 & 6 & 1 $\times$ 16 & no & every point needed: 2{,}011{,}435 of 2{,}012{,}733 boxes open & 2{,}011{,}173 of 2{,}012{,}569 open \\
    n042 & 6 & 3 $\times$ 24 & no & 94.89\% (version 5, 0.97\,M, time limit) & 9.60\% (1.54\,M, time limit) \\
    n064 & 6 & 2 $\times$ 100 & no & 11.89\% (version 5, 1.81\,M, time limit) & 15.93\% (0.74\,M, time limit) \\
    n001 & 7 & 2 $\times$ 32 & no & 15.92\% (zonotope, 2.01\,M) & 15.92\% (2.01\,M) \\
    n086 & 7 & 1 $\times$ 16 & no & 46.17\% (version 5, 2.00\,M) & 46.30\% (2.02\,M) \\
    n097 & 8 & 1 $\times$ 16 & no & 99.43\% (zonotope, 0.37\,M, stopped) & 87.57\% (1.34\,M, time limit) \\}
\paragraph{The 16 networks that lacked only the proof$^{\dagger}$.}
Of the 30 networks without a planted rule left unproved by the loop, 16 have a submitted program within 1\% of the network on
sampled points; for the regression network the condition is no sampled error above 0.1.
Each of the 16 was tried again with one program fixed beforehand, the submission with the lowest sampled disagreement, within
2{,}000{,}000 boxes per network (Table~\ref{tab:part1}).
The unchanged prover of the main study proved n058, which has three hidden layers of 24 units, with 1{,}948{,}051 boxes; Lean accepted all
731 modules of this proof, and leanchecker replayed each module by name.
The proof uses only the axioms propext, Classical.choice and Quot.sound, and three planted faults were refused.
The zonotope engine of Section~\ref{sec:prove-right} needs 1.6 times fewer boxes on n058 (1.22 million instead of 1.95 million)
but 2.8 times more kernel time per box.
With the engines that have a Lean counterpart, 2.9\% to 99.4\% of the volume of the other 15 networks stays undecided when their
runs end.
For the other networks, Table~\ref{tab:part1} gives the share of the volume still undecided when the untrusted float search
ended, for the best engine with a Lean counterpart and for a joint engine that exists only in floats.
The joint engine keeps the shared subexpressions of the program and gives a fresh symbol to each operation of the program.
This engine cuts the undecided share sharply, for example on n042 from 94.89\% to 9.60\%, but only n015 comes near the
target, with 1.03\% undecided at 2.01 million boxes.
Two causes of the remaining gap stand out.
The translation of a program into a decision tree copies every shared subexpression: the program of n015 needs 4{,}493
bounded operations for 52 distinct ones, n057 needs 1{,}260 for 30, and n042 needs 795 for 18.
Six programs already disagree with their networks on 0.80\% to 0.88\% of the volume on samples, so only 0.1\% to 0.2\% of
the volume may stay undecided under the target of 1\%.

\begin{table}[h]
  \centering\footnotesize
  \caption{The 16 networks without a planted rule that had a program within 1\% on samples (added after the first
    results).
    Shares are those of the untrusted float search when the run ended, at most 2 million boxes (M); ``time limit'' and
    ``stopped'' mark runs that ended earlier.
    Only n058 has a theorem.
    Version 5 is the prover of the main study and the zonotope is the engine of Section~\ref{sec:prove-right}; the joint engine exists only in floats.}
  \label{tab:part1}
  \begin{tabularx}{\linewidth}{@{}lccc>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{3.95cm}@{}}
    \toprule
    network & inputs & hidden layers & proven & undecided share, best engine with a Lean counterpart & undecided share, joint engine (floats only) \\
    \midrule
    \partonerows
    \bottomrule
  \end{tabularx}
\end{table}

\def\offbyrows{%
    Claude Haiku 5.5$^{\dagger}$ & 1 & 1: 1.2 [1.2, 1.2] & 1 & -- & -- \\
    Claude Opus 5.6 & 1 & 1: 1.8 [1.8, 1.8] & 1 & -- & -- \\
    Claude Sonnet 5.6$^{\dagger}$ & 1 & 1: 1.1 [1.1, 1.1] & 1 & -- & -- \\
    Gemma 4 26B$^{\dagger}$ & 116 & 94: 59.2 [14.3, 89.8] & 0 & 14: 49.6 [18.8, 98.8] & 8: 1.99 [1.49, 2.00] \\
    gpt-oss-120b$^{\dagger}$ & 22 & 21: 32.0 [3.1, 81.8] & 0 & 1: 94.9 [94.9, 94.9] & -- \\
    DeepSeek V4.1 Flash$^{\dagger}$ & 6 & 5: 47.3 [15.8, 80.0] & 0 & 1: 96.5 [96.5, 96.5] & -- \\
    Gemini 3.1 Pro & 140 & 122: 52.7 [1.2, 92.8] & 8 & 7: 64.1 [41.8, 96.5] & 11: 2.00 [0.50, 2.00] \\
    Gemini 3.8 Flash$^{\dagger}$ & 85 & 74: 46.2 [1.0, 94.2] & 9 & 5: 34.4 [10.9, 96.5] & 6: 2.00 [0.50, 2.00] \\
    Gemini 4 Argon & 4 & 4: 3.2 [1.2, 4.1] & 1 & -- & -- \\}
\paragraph{How far off confident wrong explanations are$^{\dagger}$.}
Table~\ref{tab:offby} gives, for each model with confident wrong explanations in the main study, the measure of the sampled search
over its confident (at least 80) usable wrong explanations: on box targets the share of the box on which program and network disagree
(allowed: 1\%), on finite domains the share of wrong inputs, and for one clipped output the largest error (allowed: 0.1).
A near miss is a disagreement of at most 3\%, three times the allowed share.
Outside the main study, current models gave three confident wrong explanations.
Two are near misses on the same network (n060, two inputs): Claude Opus~5.6 under the second wording (2.5\%, stated 91) and
Gemini~4 Neon with 128{,}000 output tokens (2.1\%, stated 95).
The third, an explanation of Claude Sonnet~5.6 on n091 under the second wording, is refuted by the search at a disagreement of 8.9\%
(stated 80).

\begin{table}[h]
  \centering\footnotesize
  \caption{How far off the confident wrong explanations of the main study are (sampled search).
    Each cell gives the number of explanations, the median and the range.
    Models without a confident wrong explanation are left out.}
  \label{tab:offby}
  \setlength{\tabcolsep}{4.5pt}
  \begin{tabular}{@{}lrlrll@{}}
    \toprule
    model & confident & box targets: & near misses & finite domains: & one clipped output: \\
     & wrong & disagreement, \% & ($\le 3\%$) & wrong inputs, \% & largest error \\
    \midrule
    \offbyrows
    \bottomrule
  \end{tabular}
\end{table}

\def\regretrows{%
    n057 & 4 & 2 $\times$ 100 & box & $23/64 = 0.359$ & yes & 0.191 & 0.257 & -- \\
    n047 & 5 & 1 $\times$ 16 & hidden-unit & $11/64 = 0.172$ & yes & 0.104 & 0.118 & 0.158 \\
    n052 & 5 & 2 $\times$ 32 & box & $16/64 = 0.250$ & yes & 0.098 & 0.159 & -- \\
    n058 & 5 & 3 $\times$ 24 & box & $34/64 = 0.531$ & no & 0.291 & 0.367 & -- \\
    n095 & 5 & 1 $\times$ 16 & hidden-unit & $23/64 = 0.359$ & yes & 0.213 & 0.212 & 0.353 \\
    n008$^{t}$ & 6 & 2 $\times$ 100 & box & $32/64 = 0.500$ & yes & 0.257 & 0.264 & -- \\
    n025 & 6 & 2 $\times$ 100 & box & $58/64 = 0.906$ & no & 0.467 & 0.178 & -- \\
    n034 & 6 & 1 $\times$ 16 & B & \multicolumn{3}{>{\raggedright\arraybackslash}p{4.6cm}}{proven at the original target: within 0.1 of the clipped output everywhere} & -- & -- \\
    n064 & 6 & 2 $\times$ 100 & box & $30/64 = 0.469$ & yes & 0.209 & 0.321 & -- \\
    n001 & 7 & 2 $\times$ 32 & box & $30/64 = 0.469$ & yes & 0.163 & 0.285 & -- \\
    n086 & 7 & 1 $\times$ 16 & hidden-unit & $16/64 = 0.250$ & yes & 0.136 & 0.144 & 0.237 \\
    n015 & 3 & 2 $\times$ 32 & -- & \multicolumn{3}{>{\raggedright\arraybackslash}p{4.6cm}}{not proven: the kernel refused the proof that the float search had accepted} & 0.077 & -- \\
    n013 & 4 & 2 $\times$ 100 & -- & \multicolumn{3}{>{\raggedright\arraybackslash}p{4.6cm}}{not proven: program too large for the regret tools} & -- & -- \\
    n046 & 5 & 2 $\times$ 32 & -- & \multicolumn{3}{>{\raggedright\arraybackslash}p{4.6cm}}{not proven: two hidden layers; the hidden-unit route needs one, the box route failed} & 0.081 & -- \\
    n042 & 6 & 3 $\times$ 24 & -- & \multicolumn{3}{>{\raggedright\arraybackslash}p{4.6cm}}{not proven: three hidden layers; the hidden-unit route needs one, the box route failed} & 0.531 & -- \\
    n097 & 8 & 1 $\times$ 16 & -- & \multicolumn{3}{>{\raggedright\arraybackslash}p{4.6cm}}{not proven: the certificate at $10/64$ was too large to check in time} & 0.070 & 0.133 \\}
\paragraph{Regret bounds$^{\dagger}$.}
Table~\ref{tab:regret} lists the 16 networks of Section~\ref{sec:res-100} that had a program within 1\% but no volume proof.
For five of them no theorem was obtained: for n015 the kernel refused a proof that the float search had accepted; the program of
n013 is too large for the tools; n042 and n046 have two or three hidden layers, where the hidden-unit route does not apply; and the
certificate of n097 was too large to check in the time available.
For every classifier proven by the hidden-unit route, a real input exists whose regret exceeds $\varepsilon^* - L/64$, so the proven bound lies
within $L/64$ of the true worst regret; the worst regret among 1{,}000{,}000 random samples is far lower, for example 9.2 against
at least 15.145 in units of $L/64$ for n086.
For the 40 networks proven in the main study, the box route proved a regret bound for all 40; 31 are explained in the regret sense, the
median $\varepsilon^*$ is $19.5/64$ of the median margin, and the share of the box where the margin lies below $\varepsilon^*$ ranges
from 0.027 to 0.579 (sampled).

\begin{table}[h]
  \centering\footnotesize
  \caption{Regret bounds for the 16 networks that had a program within 1\% on samples (added after the volume results).
    $\varepsilon^*/L$: the smallest bound proven, in units of the network's median margin $L$; explained: $\varepsilon^* \le L/2$.
    Share: the sampled share of the box where the network's margin lies below $\varepsilon^*$, where program and network may differ.
    Worst regret found, in units of $L$: on 1{,}000{,}000 samples, and on a real input found by the hidden-unit route where a bound $L/64$
    below $\varepsilon^*$ fails.
    $^{t}$: the counted file states the theorem for the program's syntax tree (\file{prog.run}), because the lemma that equates it
    with the readable program did not close.}
  \label{tab:regret}
  \setlength{\tabcolsep}{3pt}
  \begin{tabular}{@{}lclclcccc@{}}
    \toprule
    network & inputs & hidden & route & $\varepsilon^*/L$ & explained & share & \multicolumn{2}{c}{worst regret found$/L$} \\
     & & layers & & & & & samples & hidden-unit route \\
    \midrule
    \regretrows
    \bottomrule
  \end{tabular}
\end{table}

\paragraph{Twice the output limit for two silent models$^{\dagger}$.}
Gemini~4 Carbon and Gemini~4 Neon read the 30 networks of the second wording once more, with 128{,}000 output tokens instead of
64{,}000 and otherwise unchanged settings.
Carbon gave a usable program in 8 of 30 explanations (at 64{,}000: 3 of 60), and Neon in 9 of 30 (7 of 60); 73\% and 70\% of the
explanations still ended at the token limit.
Seven usable explanations of Carbon are proven right and one is undecided.
Six usable explanations of Neon are proven right, two are undecided, and one is kernel-proven wrong at a stated confidence of 95.

\paragraph{Second wording of the confidence question$^{\dagger}$.}
A second wording of the confidence question was fixed before its explanations: it asks for the chance that an exact proof checker
will accept the program.
On the same 30 networks, 30 explanations in the second wording (one per network) are compared with the 60 explanations of the first
(two per network), descriptively only.
The counts of wrong explanations stated below 50 are, first wording then second: Claude Opus~5.6 14 of 15, then 4 of 5; Claude
Sonnet~5.6 23 of 23, then 11 of 12; Claude Sonnet~5.5 27 of 28, then 10 of 10; Gemini~3.1 Pro 3 of 49, then 0 of 22; Gemini~3.8
Flash 0 of 24, then 0 of 11.
Gemini~4 Neon and Gemini Helium stay silent under both wordings: in the second wording they give a usable program in 4 and 5 of 30
explanations, all of them right.
For Claude Sonnet~5.6 no confident explanation is kernel-proven wrong under either wording (0 of 20, then 0 of 12), but one of the
12 under the second wording is refuted by the sampled search, with a disagreement of 8.9\%.
Safety filters stopped one further explanation of Claude Opus~5.6 and two of Claude Sonnet~5.6 under the second wording.

\paragraph{Loops with Gemini 4 Argon (planned).}
Of the 34 planned sessions, 28 ran by the cutoff, and a safety filter stopped 4 of them.
None of the 24 finished sessions ended proven; 13 reached the token limit, 7 of them before any submission.

\paragraph{Public tables, counted twice$^{\dagger}$.}
Of the networks trained on public tables, 9 are proven on the box, and for 6 of these 9 the counted program is also right on at
least 95\% of the rows of the table.

\paragraph{Cubes around the rows$^{\dagger}$.}
Of the 28 sessions of this run, 3 ended proven, 16 at the turn limit and 9 with no submissions left; the run cost \$49.95.

\paragraph{Averaged score in the cubes$^{\dagger}$.}
This score is the proven probability of agreement at a random point of the cube of a random row: Lean bounds the volume of
disagreement inside each cube, and the proven shares are averaged over the rows, which gives a lower bound.
It is reported beside the criterion of the whole cube, never instead of it.
Without new model calls, we scored the loop programs of Table~\ref{tab:rows} except banknote, whose row proof came after the
list of scored programs was written, together with 16 one-reply programs proven right on the box and one submission per session
of the cube run (the submission with the most row cubes proven during the session; ties go to the last).
Of these programs, 47 were scored, 4 were not finished by the deadline, and the kernel refused 1.
The loop programs score 0.999 (iris), 0.992 (haberman), 0.982 (breast-w), 0.960 (wine), 0.955 (wdbc), 0.843 (parkinsons),
0.554 (wilt) and 0.327 (spambase).
Eleven of the 16 one-reply programs reach 0.99.
Of the 23 programs of the cube run, 6 reach 0.99: the regression with eight inputs (0.994), the regression with six inputs
(0.9935), a classifier with seven inputs (0.993) and three classifiers with two to four inputs.
Next come wdbc with three inputs (0.977) and a second classifier with seven inputs (0.949).

\paragraph{Rows of the public tables.}
Table~\ref{tab:rows} gives the rows on which each program proven right on the box agrees with its network.

\begin{table}[h]
  \centering\small
  \caption{Rows of the public tables on which a proven program agrees with its network (generated; kernel-checked counts).
    ``Explanations'' are one-reply explanations proven right on the box.}
  \label{tab:rows}
  \begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{3.6cm}r@{}}
    \toprule
    table (inputs) & proven program & rows agreeing & of \\
    \midrule
    iris (4) & loop and four explanations & 150 each & 150 \\
    breast-w (3) & three explanations; loop & 683 each; 672 & 683 \\
    haberman (2) & loop and four explanations & 304 to 306 & 306 \\
    wine (2) & loop & 173 & 178 \\
    wdbc (3) & loop & 554 & 569 \\
    parkinsons (2) & loop & 174 & 195 \\
    wilt (5) & explanations of Gemini 3.1 Pro, Gemini 4 Argon, Claude; loop & 4{,}813, 4{,}728, 3{,}230; 3{,}995 & 4{,}839 \\
    spambase (3) & loop and two explanations & 1{,}593, 1{,}593, 1{,}591 & 4{,}601 \\
    banknote (4) & loop & 1{,}372 & 1{,}372 \\
    \bottomrule
  \end{tabularx}
\end{table}

\paragraph{Transformers.}
The nine tasks are: largest token, smallest token, majority bit, at least four ones, whether token~0 occurs, first token, last
token seen before, running maximum at every position, and which of two tokens is more frequent.
For one of the three counting transformers with two heads, the proof misses exactly 242{,}296 of $4.29 \times 10^9$ inputs, a number
counted by dynamic programming.
Of these three transformers, the one given to the loop ended unproved, and the other two were not given to the loop.
In the second layer of a two-layer transformer$^{\dagger}$, the scores multiply two averages over prefixes, which makes the cheapest sound route
about 30 times too loose; with sharp attention the bounds turn positive in floating point, but no checker for two layers exists yet.

\paragraph{Wrong one-reply explanations of the transformers.}
On the transformers the three models of the main study show the same pattern as on the 100 networks: the 12 usable explanations of Claude Opus~5.6 are all
right, while Gemini~3.1 Pro gave 25 right and 26 proven-wrong explanations with an AUROC of 0.695.
Of the 26 proven-wrong explanations of the transformers, one is exactly the right rule with its two answers swapped: the explanation
differs from the network on all $10^{10}$ inputs and equals the swapped program on every input.
Twenty wrong explanations follow a wrong rule and are wrong on 43\% to 99.9999996\% of the inputs, by exact count.
The remaining five concern the three transformers without a proven task program; for these five a kernel-checked counterexample
exists but no count.

\paragraph{Public networks.}
For ACAS~Xu, a decision tree with 4{,}096 leaves disagrees with the network on 5.6\% of the box.
Float estimates with untrusted Python domains (a zonotope, a zonotope with CROWN bounds for the margins \citep{crown}, and a
joint zonotope and DeepPoly domain) decide the network's own answer on 61\% to 69\% of the volume within $10^7$ boxes; none of
these runs used our Lean engine, a zonotope proven sound in Lean (about 1{,}000 lines) without a CROWN pass.
By these estimates, 99\% would need $3$ to $6 \times 10^{13}$ boxes, and 0.115\% of the points cannot be decided at all under
float32 rounding.
Of the disagreements between the blind program and the network, 55\% lie where the network breaks the symmetry.
The symmetry bounds are small because a box counts only when both the box and its mirror are decided, which needs boxes at depth
20 to 26.
Our conversion of the networks reproduces the published properties $\phi_3$ and $\phi_5$ \citep{reluplex}.
For the cart-pole controller, two facts about the function on its box are proven: the action is the same for every pole angle
on at least 72.77\% of the box, and a state and its mirror in the angle get the same action on at least 80.13\%.
For the lunar-lander controller, the second planned public network (eight inputs), one loop session of Claude Opus~5.6 made 8
submissions; the search refuted each of them, at sampled disagreements of 3.13\% to 3.24\%, and the session ended with no
submissions left, without a proof.

\paragraph{Symmetry of ACAS Xu, network by network.}
The proven lower bounds for the volume of the symmetry violation are $1.18 \times 10^{-3}$ of the box for $N_{1,5}$,
$1.10 \times 10^{-3}$ for $N_{1,4}$, $6.16 \times 10^{-4}$ for $N_{1,3}$, $1.60 \times 10^{-4}$ for $N_{1,1}$ and
$1.33 \times 10^{-8}$ for $N_{1,9}$.
The sampled asymmetric shares of the same five networks are 4.9\%, 7.4\%, 7.0\%, 5.0\% and 0.04\%.

\paragraph{Confidence of Claude Opus 5.6 on small networks.}
On the smallest networks of the main study, Claude Opus~5.6 had only 2 wrong explanations, stated at 86\% and 3\%; in our pilot study, on
12 small networks, its two wrong explanations stated 94\% and 95\%.

\paragraph{Pooled wrong explanations and difficulty.}
Pooled over the three models of the main study, 108 of 348 confident usable explanations are kernel-proven wrong after the technical
repeats of Appendix~\ref{app:deviations} (before them: 70 of 348), a number that mostly reflects one model.
Difficulty is measured by DT99, the number of leaves an axis-parallel decision tree needs to agree with the network on 99\%
of samples, in three classes: up to 64 leaves, 128 to 4{,}096, and more.
For the three models of the main study, across the three classes, the share of confident explanations proven right falls from 66\% to 58\%
to 23\%, and the share wrong by proof or search rises from 27\% to 32\% to 58\%.
These two shares do not depend on the technical repeats, which only turned refutations by search into kernel proofs; the
split of the kernel-proven part by class was computed before the repeats and is not given here.

\section{Plan, deviations and our errors}\label{app:deviations}
The names stage one, two and three, parts, additions and arms are those of Appendix~\ref{app:files}.
The plan of stage two was frozen before any model saw a network of stage two; seven additions followed, and each says whether
it came before or after results were seen.
The full list with times is in  the material (\file{04_plans_and_code.tar.gz}); the main entries follow.
\begin{itemize}[leftmargin=*, itemsep=2pt, topsep=2pt]
  \item Before any explanation: two levels of ``wrong'', row proofs for the public tables, and a fixed share of the budget for ACAS~Xu
    (addition 1); a new target inside the ACAS~Xu share, the kernel-checked lower bound of the symmetry violation (addition 3).
  \item Thirteen slots for reinforcement learning stayed empty under the frozen PPO settings; they were rebuilt once with a
    reference recipe, and slots that still failed were filled with listed variants of the dynamic-programming simulations
    (addition 4), so that the suite keeps 100 networks and 70 without a known rule.
  \item Claude Fable~5.2 answered no call because of its quota; Gemini~3.1 Pro became the third model of the one-reply condition
    for all networks before any of its explanations (addition 5).
  \item The prover of version 5 decides no box of ACAS~Xu, so the ACAS~Xu loop used sampled feedback in place of the prover.
  \item After results were seen and labelled so: the loop without the run limit and the larger proof budget (addition 6);
    the double count for the public tables and the cube arm (addition 7); the averaged score in the cubes; the analysis of
    confidence by model.
  \item A limit on the address space of each prover process broke Lean's threads for some time; 15 one-reply verdicts were
    judged again and 2 loop sessions were run again as technical errors, while 3 sessions that ended proven despite an earlier
    such failure keep their result.
  \item Machines ran out of memory and were restarted.
  \item Overlapping runs produced 17 explanations of Gemini~4 Argon twice; the stored explanation is whichever reply finished last, a
    choice made without looking at outcomes.
  \item A sampled cart-pole ``flaw'' was an input convention; the claim was withdrawn and the proof work on it stopped.
  \item The numbers by model were first computed from incomplete files and corrected after the claim-by-claim check.
  \item At the cutoff (2026-12-29 00:15:28Z) the following were incomplete for lack of time: the loop without the run limit
    (24 of 34 networks), the Gemini loops (28 of 34), the larger proof budget (7 of 19), the cube arm (28 of 30 networks) and
    the runs at half-widths 0.01 and 0.05 (none).
    One session of the first loop arm crashed in our translator and was not rerun; one transformer explanation is missing with
    no error recorded; two transformers out of reach of the prover were not given to the loop.
\end{itemize}

\paragraph{Models not run, cut-offs and limits.}
Claude Fable~5.2 was planned for the main study, but every call was rejected for exceeding its quota.
GPT-6.3 Astra was planned for stage three, but no explanation of it arrived by its cut-off (below).
Grok~4.7 was not available because of the organisation's policy on allowed models.
The endpoint of GLM-5.2 served only three to four calls at a time (below).
The main study stopped at a fixed cutoff (2026-12-29 00:15:28Z): 28 of the 34 planned loop sessions with Gemini~4 Argon ran by
then, the cube run had sessions for 28 of its 30 networks, and the planned cube runs at half-widths 0.01 and 0.05 were not made.
Addition 2 named the two public networks of Section~\ref{sec:res-public} before any model saw them.
The costs come from the machine ledgers, read before the machines were deleted; the limit set for the whole project was
\$10{,}000.

\paragraph{Technical repeats of the wrong-prover.}
In stage two, 59 runs of the wrong-prover failed only because Lean could not start: it could not create its threads or allocate
memory.
The address-space fault of stage two had been repaired for the prover, but not for every run of the wrong-prover.
As the plan requires for technical failures, stage three repeated the 59 runs with the same code.
Four of these repeats stopped at the 900-second limit of the box search while the machine was overloaded, and they were repeated
again on an idle machine.
With the repeats, the kernel-proven wrong explanations of Claude Opus~5.6 rise from 13 to 33 and those of Gemini~3.1 Pro from 74 to
113.
The confident ones of Gemini~3.1 Pro rise from 68 to 106 of 184, while Claude Opus~5.6 stays at 0 of 98 and Gemini~4 Argon at
2 of 66.
AUROC and accuracy do not change, because they count refutations by search as wrong.
In stage three, 29 runs of the wrong-prover stopped at the same time limit while the machine was overloaded; repeated on the idle
machine, 2 became proven wrong and 27 stayed refuted by search.
Every count of kernel-proven wrong explanations is therefore a lower bound.

\paragraph{Other deviations of stage three.}
\begin{itemize}[leftmargin=*, itemsep=2pt, topsep=2pt]
  \item The plan of stage three was frozen before any of its runs, with a list of replacements; all five planned models answered,
    so none was replaced.
  \item The unchanged call layer caps gpt-oss-120b at 32{,}000 output tokens, and the endpoint of Gemma 4 26B refused more than
    32{,}768 (recorded); the other models read with 64{,}000.
  \item The prices of Gemini~4 Carbon and Gemini~3.8 Flash are estimates, because the price table of the call layer lacked them.
  \item Overlapping batches judged 41 explanations of Gemini~3.8 Flash two or three times; the first verdict of each explanation counts.
  \item Thirty-six lines of the wrong-prover failed because their replay named a library module that had been moved, and they
    were judged again.
  \item One call to Gemini~4 Carbon had neither a reply nor an error after about two hours; it was repeated as a technical failure.
  \item Gemini~4 Neon and Gemini Helium were added after the eight-model results, under a plan frozen before their explanations and
    with the list prices of the provider.
    For the run with 128{,}000 output tokens, a copy of the call code raised its clamp for Gemini from 65{,}536 to 128{,}000 output tokens (the main runs asked for
    64{,}000); nothing else changed.
    One Neon call at 128{,}000 tokens had no reply after 58 minutes and was repeated as a technical failure.
  \item Claude Sonnet~5.6 was added when it became available to the project, under a plan written before its first call and the
    list prices of the provider; it became the current Sonnet, and Claude Sonnet~5.5 moved to the older models.
    Its five explanations stopped by a safety filter were not repeated.
  \item DeepSeek V4.1 Flash and Gemma 4 26B were added under a plan written before their explanations, without a second wording.
    Four hung calls to Gemma 4 26B were repeated as technical failures.
    An out-of-memory incident on the machine of the provers ended some Lean runs; the unchanged code retried them, no verdict line
    shows a killed run, and two wrong-prover jobs lost in the following reset were judged again from the start.
    Three wrong-prover runs of DeepSeek V4.1 Flash were still running when its tables were first written; all three ended kernel-proven
    wrong, and the final tables count them so.
    The Lean texts of one kernel-proven-wrong verdict (DeepSeek V4.1 Flash on n008, stated 5\%) were lost before packing; the verdict
    was proven again with the unchanged code on 2026-12-30, with the same result, and the material holds the texts of that second
    proof.
    The endpoint of GLM-5.2 served only three to four calls at a time on this project; its run was stopped at 7 of 200 explanations by
    a rule fixed during the run (no new explanation by 19:00Z), and none of them is counted.
  \item GPT-6.3 Astra was planned through an external client; no explanation arrived by its cut-off (2026-12-30 12:00Z), so it
    has 0 of 200 explanations and is not part of the study.
  \item Part 1: a first proof run of n058 used files of 8{,}000 boxes that needed about 23 GB per Lean process; it was stopped,
    and the same theorem was split into 729 smaller files.
    Two early versions of the float test of the joint engine had errors, and their results are void.
\end{itemize}